\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,graphicx,enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A discrete radial spectrum for planar random-cluster connectivities},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, critical phenomena, connectivity probabilities, radial asymptotics, Hankel determinants}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{\bfseries A discrete radial spectrum for planar\\random-cluster connectivities}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\date{December 16, 2026}
\begin{document}
\maketitle

\begin{abstract}
We consider the probabilities that marked points belong to prescribed distinct clusters in the critical square-lattice random-cluster model with \(1\le q<4\). We use the continuous, similarity-covariant plane point limits with a common normalization per mark. When \(m\) inner marks shrink by a factor \(\rho\) about a center, each connectivity multiplied by \(\rho^{md}\), where \(d\) is the point dimension, has an asymptotic expansion to every finite order in complex powers of the radius, powers of its logarithm and integer angular harmonics. A single set of exponents works for all finite numbers of marks. Below each real-order cutoff, the translated coefficients have finite total rank. If exactly \(r\ge2\) distinct clusters must connect the two groups, the least real order over all such tests lies between \(c r^2\) and \(C r^2\) and occurs at a real exponent with angular frequency zero. The proof bounds determinants of sampled correlations by revealing successive lattice annuli and then applies Hadamard's theorem on meromorphic continuation.
\end{abstract}

\section{A common set of orders for cluster probabilities}

Consider four sites in the plane. One can ask that the first two sites
lie in the same cluster and the last two in a different one. One can
also ask that each of the first two sites connect to its own partner
in the second pair. When the first pair approaches a point, the latter
event requires two distinct clusters to traverse a long annulus.
With more sites, the number of possible connections increases rapidly.
We study the orders in the shrinking radius that can occur in these
separate probabilities.

\subsection{Plane input}

Fix a real \(1\le q<4\). Use the critical infinite-plane
random-cluster measure \(\phi_\delta\) on the square lattice of mesh
\(\delta=1/N\), with edge parameter \(\sqrt q/(1+\sqrt q)\).
For a tuple \(z\) of \(p\) distinct points and a partition \(\Pi\)
of their indices, write \(G_\delta(\Pi)\) for the event that the
connectivity partition of the approximating lattice sites is exactly
\(\Pi\). Every block in the final partition must have size at least two.

We use the following point-limit input from
\cite[Theorem~3.1]{T6}, with the whole-plane loop convergence
of \cite[Theorem~1.1(ii)]{OAI} as in that work. For a common
per-site factor \(a_\delta>0\), one has
\[
 P_\Pi(z)=\lim_{\delta\downarrow0}a_\delta^{-p}
                \phi_\delta(G_\delta(\Pi)).
\]
These limits are continuous at distinct configurations and independent
of the site approximations. In the one-arm normalization,
\(a_\delta\) is the probability of reaching distance one from a site
in the box convention of \cite{T6}. The two-point function is
\(C_2|z_1-z_2|^{-2d}\), \(C_2>0\), where
\[
 \kappa=\frac{4\pi}{\arccos(-\sqrt q/2)},\qquad
 d=\frac{(8-\kappa)(3\kappa-8)}{32\kappa}.
\]
We need just the similarity law
\(P_\Pi(b+\lambda z)=|\lambda|^{-pd}P_\Pi(z)\)
for \(b,\lambda\in\mathbb C,\lambda\ne0\), with the map applied
to each point. Put \(P_\varnothing=1\).
The results below are implications of this point-limit input.
The lattice estimates use the spatial Markov property, positive
association, boundary comparison and buffered crossing bounds
\cite{DM,DMT}.

\subsection{The radial kernel}

An inner endpoint \(U\) consists of an ordered tuple \(x\) of \(m\)
distinct points in the open unit disk, a partition of their indices,
and an ordered list of \(r\) different blocks of that partition.
We call the listed blocks shared. Each unlisted block is private and
has at least two members. A shared block may have just one member.
An outer endpoint \(V\) has the same data for an ordered tuple \(y\)
of \(\ell\) points of modulus greater than one. Either tuple may be empty.

For equal numbers of shared blocks, identify blocks with the same
list index on the two sides, keeping every other distinction.
Write \(P\) for the density of this resulting exact partition. Define
\[
 F_{U,V}(t,\theta)=e^{-mdt}P(e^{-t+i\theta}x,y),
 \qquad t\ge0,\quad \theta\in\mathbb R/2\pi\mathbb Z.
\]
For unequal numbers of shared blocks set the entry to zero.
The factor in front removes the scaling of the inner marks.
Every exact partition under consideration arises this way.
The same rule is used at every entry of a matrix when we vary \(U,V\)
independently. In particular the ordering belongs to the endpoint.
The mesh limit always precedes the limit \(t\to\infty\).

\begin{theorem}\label{thm:main}
For fixed \(q\) and the plane input above there are coefficients
\(C_{\alpha k j}(U,V)\) indexed by
\(\alpha\in\mathbb C\) with \(\Re\alpha\ge0\),
\(k\in\mathbb Z\) and \(j\in\mathbb Z_{\ge0}\).
For every \(L\ge0\) only finitely many triples with
\(\Re\alpha\le L\) occur with a nonzero coefficient anywhere.
Put
\[
 S_L(U,V;t,\theta)=
 \sum_{\Re\alpha\le L} C_{\alpha k j}(U,V)
       e^{-\alpha t+ik\theta}t^j ,
\]
where the sum runs over these triples. For fixed \(U,V,L\) there
is \(\epsilon>0\) such that, uniformly in \(\theta\),
\[
 F_{U,V}(t,\theta)=S_L(U,V;t,\theta)+O(e^{-(L+\epsilon)t}).
\]
In particular the radial Laplace transform at fixed angle continues
meromorphically to the finite plane.

Let \(a,b\ge0\) and let \(u,v\) be angles. Define
\[
 K_L((U,a,u),(V,b,v))=S_L(U,V;a+b,u+v).
\]
For every \(h>0\) there is \(B_h<\infty\), independent of the
endpoints, their sizes and \(L\), such that
\[
             \operatorname{rank}K_L\le B_h^2 e^{2hL}.
\]
Rank is the supremum of the ranks of finite evaluation matrices.
\end{theorem}

\begin{theorem}\label{thm:orders}
For each integer \(r\ge2\), let \(A_r\) be the least real part of
an exponent with a nonzero coefficient for some pair of endpoints
with \(r\) shared blocks. This minimum exists and
\[
                      c r^2\le A_r\le C r^2
\]
for positive constants depending only on \(q\). At some such pair
\(C_{A_r,0,j}\ne0\) for some \(j\ge0\).
\end{theorem}

The expansion is asymptotic. It allows an error smaller than every
power of the radius. The rank bound counts the information in the
truncated kernels with translations and rotations included. It does
not require the powers to be real or the kernels to be positive
definite. An inclusive probability, allowing specified groups to
merge, is a finite sum of exact probabilities and inherits the
expansion.

\subsection{Context and proof}

Cluster observables and their predicted scaling dimensions have
been studied by Vasseur and Jacobsen \cite[Section~4.4]{VJ}.
Their Coulomb-gas prediction gives a specific quadratic formula
for the scalar order. Couvreur, Jacobsen and Vasseur
\cite[Section~4.2]{CJV} also distinguish sectors by spin.
Theorem~\ref{thm:orders} proves bounds of quadratic order and
the occurrence of a zero-frequency term from the lattice estimates.
It does not determine that formula.
Jacobsen and Saleur
\cite[Appendix~A]{JS} use a transfer matrix with rules for joining
and detaching marked clusters in the four-point problem. See also
Jacobsen, Ribault and Saleur \cite{JRS} for partition diagrams
and spaces of states, and Picco, Ribault and Santachiara \cite{PRS}
for the separate four-point probabilities. Cai and coauthors
\cite{Cai} propose expressions for bulk four-point functions in
critical loop models. Our question here concerns the existence and
joint rank of asymptotic expansions of the individual plane limits,
without prescribing their exponents.

The proof takes place at two different scales. On the lattice we
retain a collar of edges and the information needed to decide the
exact partition outside it. The cost of remembering the marks depends
on how many clusters cross the collar. This gives a determinant
bound independent of the number of marked sites in its exponential
rate. In the plane limit the bound applies to samples in logarithmic
radius. Hadamard's theorem on Hankel determinants gives meromorphic
continuation. Allowing continuous offsets separates frequencies that
give the same samples on a single grid. Finally, crossing estimates
bound the least order in each sector.

\section{Determinants from annular crossings}

\begin{proposition}\label{prop:det}
Fix \(h>0\). There is \(B_h<\infty\) and there are finite constants
\(D_U,D_V\) for the respective endpoints such that, for any \(s,n\geq 1\),
any \(s\) row endpoints \(U_i\) and \(s\) column endpoints \(V_j\), and
any offsets \(a_i,b_j\geq 0\) and angles \(u_i,v_j\), one has
\[
 \left|\det\big[F_{U_i,V_j}(nh+a_i+b_j,u_i+v_j)\big]_{i,j=1}^s\right|
 \leq
 \left(\prod_{i=1}^s D_{U_i}D_{V_i}\right)
 \left(\frac{B_h}{\sqrt{s}}\right)^{(n-1)s}.
\]
The endpoint constants can depend on \(h\) and the corresponding base
tuples. The constant \(B_h\) is independent of their locations, counts
and partitions.
\end{proposition}

We expose the lattice from the inside out across a sequence of annuli.
At each cut the number of necessary connectivity records is bounded in
terms of the number of physical crossing clusters. A conditional
Gaussian bound on that number supplies a uniform Hilbert--Schmidt
bound for each step between cuts.

\subsection{Local comparison of FK marginals}

We use buffered primal and dual crossing estimates at fixed aspect
ratios \cite[Theorem~2.1]{DM}, the FK spatial Markov property and
monotonicity with respect to the boundary wiring. An annulus with
fixed ratio of radii has positive probabilities, bounded uniformly in the exterior
configuration, of a primal circuit and of a dual circuit in a
buffered subannulus. Each circuit is obtained by requiring crossings
of finitely many overlapping rectangles of fixed aspect ratios.
The crossings intersect by planarity, and positive association
bounds the probability of their intersection. These facts apply
also to square annuli and at all sufficiently fine meshes for the
chosen geometry.

We will use a comparison for every fixed positive buffer. Let \(E\)
be the edges observed in a disk and let \(G\) be the graph in a
concentric larger disk whose radius is a fixed factor greater than
that of the observation. The same argument works for concentric
squares. Write \(P_\psi\) and \(P_0\) for the marginal laws on \(E\)
under outer wiring \(\psi\) and free boundary, respectively. There
is \(C<\infty\) depending only on \(q\) and the radius ratio such that
\begin{equation}\label{eq:local-ratio}
 C^{-1}\leq \frac{P_\psi(\omega)}{P_0(\omega)}\leq C
 \qquad(\omega\in\{0,1\}^{E}).
\end{equation}
Indeed, the likelihood ratio is increasing in the observed edges.
For configurations differing by the opening of one edge, the
quotient of the two likelihood ratios is the quotient of the
conditional opening odds under \(\psi\) and free boundary given the
other observations. The conditioned laws on the remaining edges
are FK laws with ordered boundary wirings, so this quotient is at
least one.

To bound the ratio at the all-open configuration, under free
boundary select the outermost open simple circuit surrounding \(E\)
in a buffered annulus within the gap. The choice of the outermost
circuit is measurable on the circuit and its exterior. Indeed, an
open circuit extending beyond a candidate circuit can be joined
with it along the exterior arcs to obtain a surrounding circuit
using only edges on and outside the candidate. Given the selected
circuit and its exterior, its interior has wired boundary. For
each fixed circuit this wired law dominates the interior marginal
under \(\psi\), by conditioning under \(\psi\) on the exterior of
that fixed circuit. The circuit has probability at least \(c>0\),
so \(P_0(E\text{ all open})\geq cP_\psi(E\text{ all open})\).
For the all-closed configuration, explore under \(\psi\) all
physical open clusters touching the boundary of \(G\), exposing
their incident edge boundaries. A dual circuit in the gap ensures
that this exploration avoids the endpoints of \(E\), an event of
probability at least \(c'>0\). In each such exploration history
the remaining graph has free boundary and contains \(E\).
Restoring the removed edges in a free graph only increases the
edge law, so the conditional all-closed probability on \(E\) is
at least \(P_0(E\text{ all closed})\). These two bounds prove
\eqref{eq:local-ratio}.

In the plane law, conditioning outside \(G\) gives a mixture of
wired laws of the preceding kind. Consequently the law of observations
in the smaller disk given any event in the exterior of \(G\) is
comparable to its unconditional marginal, with constants depending
only on the ratio. Bayes' formula also bounds the conditional law
of any such exterior observation given the smaller disk by a
constant times its unconditional marginal. Both statements hold
pointwise on finite observations of positive probability. We use
the first for local events in disjoint buffered boxes and the
second to bound the law of a later collar given the past inside a cut.

\subsection{Crossing clusters and one-site arms}

A lattice collar is the difference of the edge sets in two
concentric disks or squares. Its inner and outer boundaries are
the respective interfaces with the adjacent regions. A physical
crossing cluster is a component of the open edge configuration of
the collar meeting both interfaces, with all connectivity computed
using only the edges of the collar.

\begin{lemma}\label{lem:packet}
For a collar with fixed ratio of radii, let \(k\) be its number of
physical crossing clusters. For constants \(c,C>0\), uniformly in
the exterior configuration and at sufficiently fine mesh,
\[
  \mathbb P_\delta(k\geq t\mid\text{edges outside the collar})
      \leq C\exp(-ct^2)\qquad(t\geq 0).
\]
\end{lemma}

\begin{proof}
First consider a square or round annulus with radii \(w\) and \(2w\),
with \(w\) larger than a fixed number of mesh units. In a prescribed
order explore the physical open clusters touching its inner boundary.
Complete each explored cluster, including its incident closed
edges. The choice to stop upon completing a crossing cluster is
measurable in the explored edges. The residual FK law has boundary
identifications only among vertices on the original boundary. In
particular no edge connects an explored cluster to the unexplored
graph. Restore the removed edges and wire the whole original
boundary. The resulting law dominates the residual law, by
monotonicity first in the wiring and then under removal of the
conditioning that the missing edges are closed. This wired law
has a probability bounded below of an interior dual circuit
which blocks any physical crossing. Thus, at each stopping time,
the conditional probability of finding one more physical crossing
cluster is at most \(1-\eta\) for a fixed \(\eta>0\). The same bound
holds at the start. The count has tail at most \((1-\eta)^j\) at
integer \(j\), uniformly in the initial exterior wiring. In
particular its conditional exponential moment for some
\(\lambda>0\) is bounded by a constant.

Now measure radii in mesh units and write \(R\) for the inner radius
of the collar in the lemma. Fit \(J\) concentric disjoint layers
of thickness \(w\asymp R/J\) between its boundaries. In the
middle of each layer put centers spaced at order \(w/100\) along
the middle contour, using at most \(C_1J\) centers. Around each
center use a subannulus of radii \(w/20\) and \(w/10\), adjusting
the cut locations by lattice rounding. The subannuli stay within
the layer, provided \(w\) exceeds a sufficiently large fixed
number of mesh units. A path crossing the full collar has a
vertex on the middle contour up to one mesh step, hence inside
one of the small inner disks. It also reaches outside the
corresponding small outer disk, so a segment crosses the
subannulus. Paths from distinct full-collar clusters assigned
to the same subannulus give distinct physical crossing clusters
there. Therefore \(k\leq S\) for every layer, where \(S\) is the
sum of its local crossing counts.

The subannuli within a layer can be colored with a bounded number
\(b\) of colors so that the edge sets within each color are disjoint.
Indeed, centers with overlapping outer disks are separated along
the contour by at most a fixed multiple of the center spacing.
Successively conditioning on the edges off each subannulus and
using the first exponential moment bound controls the moment for
the sum in a single color by a product. Conditional H\"older
across the \(b\) colors, taking \(\theta=\lambda/b\), gives
\[
 \mathbb E_\delta[e^{\theta S}\mid\text{edges outside the layer}]
       \leq e^{C_2 J}.
\]
The \(J\) layers are disjoint. Since \(k\geq t\) implies \(S\geq t\)
in each layer, the conditional exponential bound and successive
conditioning off the layers give
\[
 \mathbb P_\delta(k\geq t\mid\text{edges outside the collar})
      \leq \exp(C_2 J^2-\theta t J).
\]
There are at most \(C_3R\) inner boundary vertices, so \(k\leq C_3R\).
For \(t\leq C_3R\) and \(t\) sufficiently large choose
\(J=\lfloor\varepsilon t\rfloor\) with \(\varepsilon>0\) small
enough that the layer thickness condition holds and
\(C_2J\leq\theta t/2\). This gives the Gaussian bound. Increasing
the prefactor covers bounded \(t\).
\end{proof}

\begin{lemma}\label{lem:arms}
Let \(\pi_\delta(b)\) be the plane probability that a lattice
site has an open arm to the boundary of its disk of physical
radius \(b\). There are \(c,C>0\), uniform in \(b\), such that
for each fixed \(b>0\),
\[
 c b^{-d}\leq\liminf_{\delta\to 0}
            \frac{\pi_\delta(b)}{a_\delta}
 \leq\limsup_{\delta\to 0}\frac{\pi_\delta(b)}{a_\delta}
 \leq C b^{-d}.
\]
\end{lemma}

\begin{proof}
Use two translates of the lattice disk with centers separated
by \(3b\) up to rounding. In each demand an arm and an open circuit
surrounding the center between radii \(b/2\) and \(3b/4\). Demand
also an open crossing of a rectangle along the line of centers,
whose two end sides lie strictly inside the disks of radius \(b/2\).
The arms and the rectangular crossing meet the respective circuits
by planarity, so these events imply connection of the two sites.
The circuit and rectangle probabilities have a uniform positive
lower bound. Positive association bounds the two-point probability
from below by \(c_0\pi_\delta(b)^2\).

For the reverse inequality, a connection between centers at distance
\(5b\) up to rounding forces an arm in each of their two \(b\)-disks.
Their disks of radius \(2b\) are disjoint. Conditioning outside
one enlarged disk and applying \eqref{eq:local-ratio} bounds the
probability of the intersection by \(C_0\pi_\delta(b)^2\).
The two-point scaling hypothesis gives a positive constant times
the separation to the power \(-2d\) for the two-point probability
divided by \(a_\delta^2\). Apply it at the two separations to
obtain the bounds.
\end{proof}

\subsection{Connectivity at a cut}

We work in the plane law at a common mesh \(\delta\). The past at
a cut consists of all edges of the disk ending at the cut. Given
the past, the future FK law depends only on the partition of the
boundary vertices induced by open paths in the past. To obtain
this property for the plane law, apply the spatial Markov
property in finite free boxes and pass to the plane limit for
each finite past configuration and each cylinder event in the
future. The finite past configurations have positive probability
by finite energy. Equality of the conditional cylinder laws
gives equality of the conditional laws of the entire future.

Consider a collar ending at the cut and retain its edge
configuration \(W\). Number its \(k\) physical crossing clusters
in a fixed order. Among components touching the outer cut,
only these crossing clusters can acquire additional
identifications through the past inside the inner cut of the
collar. Thus the partition of these \(k\) clusters by connectivity
in the past, together with \(W\), reconstructs the full wiring
on the outer boundary. Call the resulting classes containing
crossing clusters the crossing classes.

We use marked join and detachment rules as in FK transfer matrices
\cite[Appendix~A.1]{JS}. All inner marks are present before the
first collar. At a cut,
a component is live if it meets the outer boundary. Each
marked live component meets the inner marks and thus belongs
to a crossing class. For connectivity testing we call a block
of the row partition a demand. The state records which crossing
classes carry marks, and partitions these marked classes by
demand. The \(r\) shared demands form an ordered list of
distinct parts of this latter partition. The private demands
need no names beyond equality of their parts. An actual
component carrying marks from different demands is rejected.
A demand may lose a component from the live boundary only
when the demand is private and the lost component contains
the entire demand. In that case erase it. The criterion is
applied to every component at the first cut, including
components wholly inside the collar's inner boundary.

For each step from a cut to a later collar, reveal the gap and
the new collar using the FK conditional law determined by the
unlabelled wiring at the old cut. Compute the resulting
components with that wiring included. Carry each marked class
to the component containing it. Reject a component carrying
distinct demands. For each demand inspect all resulting
components carrying it. If any of them misses the new outer
boundary, reject unless there is just one such component
carrying the demand in total and the demand is private. In
that case erase the demand. Thus two fragments of a private
demand disappearing at the same step cause rejection. A
private demand carried by a single component still at the
boundary remains marked. Each remaining marked component
crosses the new collar, and \(r\) is preserved on all
unrejected histories. This establishes the state description
by induction. The exploration uses the original FK
probabilities, and discarding rejected histories gives a
subprobability transition.

At the final cut assign the value zero if the shared counts
differ. Otherwise reveal the entire future with its true FK
conditional law, combine it with the saved boundary wiring and
give the exterior marks their prescribed demands. The shared
demands use the common ordered identities and the exterior
private demands receive fresh identities. Accept exactly when
each remaining demand lies on one component and each component
carries at most one demand. Every erased demand is already
connected and lies in a past component with no access to the
future. Rejected histories could never give the prescribed
exact partition. The final test therefore gives exactly the
required verdict, including when one or both endpoints are
empty. It depends on the row data only through the final state.

For a fixed \(W\) with \(k\) crossings, the number of records
over all endpoint types is at most
\[
 A(k)=\operatorname{Bell}(k)^2\,2^k
           \sum_{r=0}^{k}(k)_r
     \leq \exp\!\big(C(1+k)\log(2+k)\big).
\]
The two partition bounds count the actual crossing classes and
the grouping by demands. The factor \(2^k\) bounds the choice
of marked classes, and \((k)_r\) is the number of ordered
choices of \(r\) distinct elements from \(k\). We use
\(\operatorname{Bell}(0)=(0)_0=1\).
Keep only realizable wirings. For each collar let \(\nu\) be
its unconditioned \(W\)-marginal times counting measure on
records allowed for \(W\). Lemma~\ref{lem:packet} bounds its
mass uniformly in the mesh and the scale for each fixed
collar ratio.

Suppose that successive collars have a fixed positive
logarithmic gap. By \eqref{eq:local-ratio} and its exterior
consequence, the conditional law of the next \(W\) given
the revealed past at the old cut is bounded by \(C\) times
the next collar marginal. For a specified next record we
may discard both the restriction to that record and the
requirement of survival to obtain the same bound. The
transition from collar \(j\) to collar \(j+1\) consequently
has a nonnegative kernel bounded by \(C\) with respect to
\(\nu_{j+1}\). As an operator \(T_j\) from \(L^2(\nu_{j+1})\)
to \(L^2(\nu_j)\), its Hilbert--Schmidt norm is at most
\(C\sqrt{\nu_j(1)\nu_{j+1}(1)}\). These bounds apply
simultaneously to all row and column types.

\subsection{The determinant estimate}

\begin{proof}[Proof of Proposition~\ref{prop:det}]
Write \(m_i\) and \(\ell_j\) for the row and column site counts.
Use scalar covariance to express the entries as
\begin{equation}\label{eq:det-sampling}
 F_{U_i,V_j}(nh+a_i+b_j,u_i+v_j)
 =
 e^{-m_i d a_i}e^{\ell_j d(nh+b_j)}
 P\big(e^{-a_i+iu_i}U_i,e^{nh+b_j-iv_j}V_j\big),
\end{equation}
where the transformations act on the sites and the pattern
is the prescribed matching of the endpoint partitions. When the
numbers of shared blocks differ we read both sides as zero. Install
\(n\) collars with log-radius intervals
\[
    [jh+h/4,jh+h/2],\qquad 0\leq j<n.
\]
The gaps and collar ratios are fixed by \(h\), so the transition
norms are bounded by \(B_h\) uniformly. The same collars are
used for all the matrix entries. All the row sites lie inside
the first collar and all the column sites lie outside the last
cut.

For a nonempty base tuple choose a disk radius \(b_U>0\) or
\(b_V>0\) so that the twice-enlarged disks about its sites
are pairwise disjoint and lie on the correct side of the unit
circle. At a row site impose an arm in its disk of radius
\(b_U e^{-a_i}\) and at a column site use radius
\(b_Ve^{nh+b_j}\). The enlarged row disks stay inside the
first collar and the enlarged column disks stay outside the
last cut. Requiring these arms preserves the exact-partition
verdict. Every mark ultimately belongs to a block of size at
least two, and all other marks are outside its disk. Empty
tuples use the event of probability one.

Define \(f_i\) as the density with respect to \(\nu_1\) of
the first state law restricted to the row arm events and to
unrejected histories, multiplied by \(e^{-m_i d a_i}/a_\delta^{m_i}\).
For any given first collar configuration the probability of the
intersection of row arms is at most a constant times the
product of their plane probabilities. Indeed, one can condition
outside each enlarged disk in turn and apply the interior
comparison to its arm, since all other arm events and the
collar are measurable there. Dropping the specified record
and the rejection restriction gives the resulting bound on
\(f_i\) pointwise. Define \(g_j\) as the final acceptance
probability with the column arm events imposed, multiplied
by \(e^{\ell_j d(nh+b_j)}/a_\delta^{\ell_j}\). Given any
realizable last state its future law comes from conditioning
on a realization of the past with the corresponding wiring.
That past is outside every enlarged column disk. Successive
conditioning and the same interior comparison bound the
intersection of column arms by a constant times the product
of their plane probabilities. Dropping the acceptance
condition gives the pointwise bound on \(g_j\).

The constants in the successive comparisons depend only on
\(q\), the fixed enlargement ratio and the number of relevant
arms. For fixed \(n\) and endpoint parameters,
Lemma~\ref{lem:arms} now gives
\[
 \limsup_{\delta\to0}\|f_i\|_{L^2(\nu_1)}\leq D_{U_i},
 \qquad
 \limsup_{\delta\to0}\|g_j\|_{L^2(\nu_n)}\leq D_{V_j}.
\]
Indeed, the row arm factors divided by \(a_\delta^{m_i}\)
have upper bound in the limit proportional to
\((b_U e^{-a_i})^{-m_i d}\), which cancels the offset in
the prefactor. The analogous column bound is proportional to
\((b_Ve^{nh+b_j})^{-\ell_j d}\) and cancels its prefactor.
The masses of the reference measures are uniformly bounded.
In particular the constants in these limiting bounds depend
only on the base tuples and \(h\).

At mesh \(\delta\) the matrix of normalized exact-partition
probabilities is
\(\big[\langle f_i,T_1\cdots T_{n-1}g_j\rangle\big]_{i,j=1}^{s}\).
The transition product is the identity when \(n=1\). Its
determinant is the inner product of the wedge of the row
vectors with the image of the wedge of the column vectors
under the \(s\)-th exterior power of the product. The norm
of a wedge of vectors is at most the product of their norms.
If \(\sigma_l(T_j)\) are the singular values in decreasing
order, submultiplicativity and the arithmetic--geometric
mean inequality give
\[
 \left\|\bigwedge\nolimits^s(T_1\cdots T_{n-1})\right\|
 \leq \prod_{j=1}^{n-1}\prod_{l=1}^{s}\sigma_l(T_j)
 \leq \prod_{j=1}^{n-1}
       \left(\frac{\|T_j\|_{\mathrm{HS}}}{\sqrt{s}}\right)^s
 \leq \left(\frac{B_h}{\sqrt{s}}\right)^{(n-1)s}.
\]
Singular values beyond the rank are taken to be zero. Finally,
fix the full finite collection of probes and use a single
mesh tending to zero for the whole matrix. Its entries tend
to \eqref{eq:det-sampling} by the scalar limit hypothesis.
The determinant is continuous in these entries and the
endpoint norm bounds hold in the same limit.
\end{proof}

\section{Asymptotic expansion and common rank}\label{sec:expansion}

Fix $h>0$. In the matrix of Proposition~\ref{prop:det}, the row data
$(U_i,a_i,u_i)$ and the column data $(V_j,b_j,v_j)$ are chosen independently.
In particular, the scalar covariance identity for a pair with counts $m,\ell$ is
\[
 F_{U,V}(nh+a+b,u+v)
 =e^{-md a}e^{\ell d(nh+b)}
 P(e^{-a+iu}x,e^{nh+b-iv}y),
\]
where $P$ uses the exact partition associated with $U,V$. Entries with
unequal numbers of shared blocks are zero. For each fixed $s$ and finite
choice of probes, Proposition~\ref{prop:det} gives
\begin{equation}\label{eq:exp-nth-root}
 \limsup_{n\to\infty}
 \big|\det [F_{U_i,V_j}(nh+a_i+b_j,u_i+v_j)]_{i,j=1}^s\big|^{1/n}
 \le (B_h/\sqrt{s})^s.
\end{equation}
The factor $(n-1)s$ in the proposition gives the exponent $s$ after
taking the $n$th root and letting $n$ tend to infinity. The same bound
holds after fixed finite linear combinations in the rows or columns.
With base endpoints fixed, it also holds for independent integrations
of the offsets in each row or column against finite complex measures.
Indeed, multilinearity and Fubini's theorem in the determinant bound
give the product of the total variations as an additional factor.
The endpoint constants in the proposition are independent of the
offsets.

\subsection{Meromorphy on a radial grid}\label{subsec:radial-grid}

First fix $U,V$ and write $F=F_{U,V}$. The function $F$ is continuous by
the hypothesis on scalar limits. It is bounded on $t\geq0$ uniformly
in the angle. To see the bound, choose disjoint boxes about the inner
marks with sizes proportional to $e^{-t}$ and disjoint boxes of fixed
size about the outer marks. The proportionality constants may be
chosen for the fixed pair uniformly over $t\geq0$ and the angle.
Every mark in a contributing pattern must connect to the boundary of
its box. Require only the arm to half the box radius. Condition
successively outside the original boxes and use the buffered
comparison of Section~2 to bound each conditional probability
by a constant times the corresponding plane probability.
Lemma~\ref{lem:arms} now gives a product bound.
After the per-site normalization and the mesh limit this is a bound
on $P$ by a constant times $e^{mdt}$. Empty tuples contribute an empty
product.

Let $X=[0,2h]\times\mathbb S^1$ and let $\mu$ be a finite complex
measure on $X$. Put
\[
 c_n(\mu)=\int_X F(nh+a,u)\,d\mu(a,u),\qquad
 G_\mu(z)=\sum_{n\geq0}c_n(\mu)z^n.
\]
In the $s$ by $s$ Hankel matrix $[c_{n+i+j}(\mu)]_{i,j=0}^{s-1}$,
entry $(i,j)$ is the integral with row offsets $(ih+a,u)$ and column
offsets $(jh,0)$. Multilinearity integrates the rows independently.
Writing $H_s(\mu)$ for the $n$th-root limsup of the modulus of this
determinant, we obtain
\begin{equation}\label{eq:hankel-root}
 H_s(\mu)\le (B_h/\sqrt{s})^s.
\end{equation}
Let $R_j(\mu)$ be the radius of meromorphic continuation of $G_\mu$
with at most $j$ poles counted with multiplicity. Hadamard's theorem
\cite[Theorem~2.3]{B} gives $R_j=H_j/H_{j+1}$ with $H_0=1$ when the
denominator is positive. The Hankel indexing agrees with the theorem
after reversing the columns and replacing the starting coefficient
index by $n+s-1$. This fixed shift leaves the $n$th-root limsup
unchanged. If a first $H_j$ vanishes, $R_{j-1}=\infty$. Otherwise,
multiplying the first $s$ radii and using their monotonicity gives
\[
 R_{s-1}(\mu)\ge H_s(\mu)^{-1/s}\ge\sqrt{s}/B_h.
\]
The same lower bound holds whenever one of these radii is infinite.
Thus $G_\mu$ is meromorphic on the finite plane.

There is a common bound on poles for all $\mu$. Given a disk of radius
$R$, choose $s$ with $R<\sqrt{s}/B_h$. For any finite list of measures,
a linear combination outside a finite union of proper hyperplanes
retains the highest pole order attained at every pole in the list.
Its total pole order in the disk is at most $s-1$, so the union for
that list has total order at most $s-1$ when each location is counted
with its maximal order. If the union over all measures had larger
total order, finitely many measures would witness it. This gives the
same bound on the full union.

The series $G(z)=\sum_{n\geq0}F(nh+\cdot,\cdot)z^n$ initially
converges in $C(X)$. In any fixed disk let $Q$ be a polynomial whose
zeros cancel the common poles, with their maximal orders, in that
disk. Write $w_n\in C(X)$ for the coefficients of $QG$ near $z=0$.
For each radius $\rho$ strictly inside the disk and each $\mu$, scalar
Cauchy estimates for $QG_\mu$ give
$\sup_n \rho^n|\langle\mu,w_n\rangle|<\infty$. Finite complex measures
are the dual of $C(X)$, so the uniform boundedness principle gives
$\sup_n \rho^n\|w_n\|_{C(X)}<\infty$. The series for $QG$ therefore
converges in norm throughout the disk. Dividing by $Q$ and using
uniqueness on overlapping disks yields a $C(X)$-valued meromorphic
continuation of $G$.

Choose $M>0$ such that the circle $|z|=e^{Mh}$ contains no pole. For a
pole $1/\lambda$ inside this circle let $d_\lambda$ be its order.
Each principal part is a linear combination of $(1-\lambda z)^{-p}$
with coefficients in $C(X)$, for $1\le p\le d_\lambda$. Its Taylor
coefficients are $\lambda^n$ times polynomials in $n$. Subtracting those
principal parts and applying a Cauchy estimate on the circle gives
\begin{equation}\label{eq:grid-expansion}
 F(nh+a,u)=
 \sum_{|\lambda|>e^{-Mh}}\lambda^n
       \sum_{j=0}^{d_\lambda-1} n^j p_{\lambda,j}(a,u)
       +O(e^{-Mhn})
\end{equation}
uniformly on $X$, with $p_{\lambda,j}\in C(X)$. All the poles lie at
$|z|\geq1$ by the original norm-convergent series on $|z|<1$, so
$|\lambda|\leq1$.

\subsection{Continuous radial and angular modes}\label{subsec:continuous-modes}

We use uniqueness of finite exponential-polynomial sequences. If
$\sum_\nu \nu^n P_\nu(n)=O(\eta^n)$ for distinct $\nu$ with
$|\nu|>\eta$, all the polynomials $P_\nu$ vanish. For each $\lambda$,
apply $\prod_{\nu\ne\lambda}(E-\nu)^{1+\deg P_\nu}$, where $E$ is
forward shift in $n$ and zero terms are omitted from the product. This
annihilates the other terms and multiplies the leading coefficient of
$P_\lambda$ by a nonzero factor. A nonzero polynomial times
$\lambda^n$ cannot be $O(\eta^n)$.

For each $\lambda$ in \eqref{eq:grid-expansion} choose $\sigma_\lambda$
with $e^{h\sigma_\lambda}=\lambda$. With $t=nh+a$, rewrite its term as
\[
 \lambda^n\sum_{j=0}^{d_\lambda-1} n^j p_{\lambda,j}(a,u)
 =e^{\sigma_\lambda t}
   \sum_{j=0}^{d_\lambda-1}t^j g_{\lambda,j}(a,u).
\]
This change of polynomial basis gives continuous $g_{\lambda,j}$.
For $h\le a\le 2h$, the same $t$ can be written as
$(n+1)h+(a-h)$. Comparing the two expansions by sequence uniqueness
shows that $g_{\lambda,j}(a,u)=g_{\lambda,j}(a-h,u)$ for each $j$.
We henceforth regard each $g_{\lambda,j}$ as a continuous function on
$(\mathbb R/h\mathbb Z)\times\mathbb S^1$.

We show that these periodic coefficients have finite Fourier support.
Fix $\lambda$ and descend in $j$ from $d_\lambda-1$. For $a,b\in[0,h]$
apply the difference operator
\[
 D(E)=(E-\lambda)^j
        \prod_{\nu\ne\lambda}(E-\nu)^{d_\nu}
\]
to $F(nh+a+b,u+v)$, where the product runs over the other retained
poles in \eqref{eq:grid-expansion}. Multiply the resulting kernel by
$e^{-\sigma_\lambda(a+b)}$ and call it $A_n(a,u;b,v)$. Since each shift
adds a fixed nonnegative multiple of $h$ to the column offset, matrices
formed from $A_n$ satisfy \eqref{eq:exp-nth-root}, also after fixed row
integrations. The additional multiplier factors into independent row
and column factors.

The other poles and the degrees below $j$ have been annihilated.
The degree $j$ contributes a fixed nonzero constant times
$\lambda^n g_{\lambda,j}(a+b,u+v)$. More precisely,
\begin{equation}\label{eq:alias-kernel}
 \lambda^{-n} A_n(a,u;b,v)
 =c_j g_{\lambda,j}(a+b,u+v)+w_n(a,u;b,v)
   +O\big((e^{-Mh}/|\lambda|)^n\big),
\end{equation}
where $c_j=j!(\lambda h)^j\prod_{\nu\ne\lambda}
(\lambda-\nu)^{d_\nu}$. The error is uniform. By the induction
hypothesis the higher degrees have finite Fourier support. Each of
their contributions to $w_n$ is a polynomial in $nh+a+b$ times a
Fourier character in $(a+b,u+v)$. Thus every column of $w_n$ lies in a
fixed finite-dimensional space $W$ of row functions, independent of
$n$. Use the row space $Y=C([0,h]\times\mathbb S^1)$ with the two
radial endpoints distinct. This accommodates the polynomial factors
in $a$ in $W$.

Suppose $g=g_{\lambda,j}$ had infinitely many nonzero Fourier
coefficients. Its translates on the torus would have infinite span in
$Y$. Indeed, a finite-dimensional span would be closed, so integrating
these translates against each conjugate character would put the
corresponding Fourier coefficient times the character in the span.
Distinct characters are linearly independent in $Y$. The span modulo
$W$ would then also be infinite dimensional. For any $s$, choose $s$
actual column translates, indexed by $(b_l,v_l)$, independent modulo
$W$. On their span together with $W$, choose $s$ linear functionals
annihilating $W$ whose matrix on the chosen translates is the identity.
They are bounded on this finite-dimensional space, hence extend to
$Y$ by Hahn--Banach and are represented by finite complex measures.
Applying them to \eqref{eq:alias-kernel} gives a determinant for
$A_n$ whose modulus has $n$th root tending to $|\lambda|^s$, since
its matrix after division of each entry by $\lambda^n$ tends to
$c_j I_s$. Equation~\eqref{eq:exp-nth-root} would require
$|\lambda|\le B_h/\sqrt{s}$ for every $s$. This contradiction proves
that only finitely many Fourier coefficients are nonzero. Density of
trigonometric polynomials identifies $g$ with its finite Fourier sum,
completing the induction.

A Fourier mode $(p,k)\in\mathbb Z^2$ of $g_{\lambda,j}$ now contributes
an exponential $e^{-\alpha t+ik\theta}$ times $t^j$, with
$\alpha=-\sigma_\lambda-2\pi i p/h$. In particular
$\operatorname{Re}\alpha\geq0$. Taking $a\in[0,h]$ in the grid
expansion gives an error $O(e^{-Mt})$ uniformly in $\theta$.
For any real $L$, choose a pole-free cutoff $M>\max(0,L)$ and keep all
terms with $\operatorname{Re}\alpha\le L$. The finitely many discarded
terms and the error together are $O(e^{-(L+\epsilon)t})$ for some
$\epsilon>0$. The coefficients through $L$ are unique. To see this,
project a difference of two such expansions onto each angular
Fourier mode and sample $t$ at integer multiples of a positive step
for which the finitely many distinct radial exponents have distinct
exponentials. The forbidden steps form a discrete set for each pair
of distinct exponents. The sequence uniqueness argument applies
with error exponent strictly beyond $L$. This also proves agreement
of the coefficients from different cutoffs and sampling periods.

For each fixed $U,V$, the Laplace transform in $t$ initially exists
for $\operatorname{Re} z>0$. Integrating an expansion with error
$O(e^{-Mt})$ extends it to $\operatorname{Re}z>-M$. Each retained term
contributes
\[
 \frac{j!\,C_{\alpha k j}(U,V)e^{ik\theta}}{(z+\alpha)^{j+1}},
\]
and the remaining integral is holomorphic there, with convergence
locally uniform in $z$ and uniform in $\theta$. The error bound at
large $t$ suffices since the difference between $F$ and the finite
sum is continuous on bounded intervals. Uniqueness on overlaps and
arbitrarily large $M$ give meromorphic continuation to the finite
plane.

\subsection{Finite witnesses for the common rank}\label{subsec:common-rank}

Fix a real cutoff $L\ge0$ and finite collections of base endpoints on
both sides. On these collections, let $K$ be the finite expansion
through $L$ evaluated at $(a+b,u+v)$ for independently augmented
endpoints $(U,a,u)$ and $(V,b,v)$, with $a,b\geq0$. We use this finite
sum also at small offsets. For the finite base collections, the
asymptotic error at $t=nh+a+b$ is $O(e^{-(L+\epsilon)nh})$ at each
fixed set of offsets, with one positive $\epsilon$ chosen for all
base pairs. Coefficients absent from a pair are zero.

Let $\mathcal H$ be the span of the actual columns of $K$, viewed as
functions of the augmented row endpoint. It has finite dimension
$s$ because each component at a base endpoint is an
exponential-polynomial in $(a,u)$ with a finite list of exponents and
degrees. The case $s=0$ is immediate. Translation by $(h,0)$ in the
row offsets defines an operator $T$ on $\mathcal H$ because it sends
each column to the column with $b$ replaced by $b+h$. In the ambient
finite exponential-polynomial space this operator is triangular on
the polynomial degrees for a fixed $(\alpha,k)$, with eigenvalue
$e^{-\alpha h}$. Its restriction to $\mathcal H$ is injective and hence
invertible. All eigenvalues of the restriction have modulus at
least $e^{-Lh}$. Its Jordan form thus gives, for fixed $C,J$,
\begin{equation}\label{eq:rank-translation}
 |\det T^n|\ge e^{-Lhns},\qquad
 \|T^{-n}\|\le C(1+n)^J e^{Lhn}.
\end{equation}

Choose $s$ actual columns forming a basis of $\mathcal H$. Evaluations
at actual augmented row endpoints span the dual of $\mathcal H$,
since a function annihilated by all evaluations vanishes. Choose $s$
such evaluations forming a dual-space basis and let $M_0$ be the
invertible matrix of the selected columns on those rows. The matrix
$M_n$ of the same columns translated by $(nh,0)$ in the row variable
has determinant $(\det M_0)(\det T^n)$. Its inverse satisfies the
second bound in \eqref{eq:rank-translation} up to a fixed factor.
The actual matrix of $F$ on this witness equals $M_n+\Delta_n$,
where $\|\Delta_n\|=O(e^{-(L+\epsilon)nh})$. Thus
$\|M_n^{-1}\Delta_n\|\to0$ and
\[
 \det(M_n+\Delta_n)=(\det M_0)(\det T^n)(1+o(1)).
\]
All selected endpoints and offsets are fixed as $n$ varies, so
\eqref{eq:exp-nth-root} applies to the actual matrix. Comparison with
\eqref{eq:rank-translation} gives
\begin{equation}\label{eq:common-rank}
 e^{-Lhs}\le (B_h/\sqrt{s})^s,
 \qquad s\le B_h^2 e^{2hL}.
\end{equation}

The rank bound also forces finiteness of the global
label set through $L$. Within any finite base collections, expand
$K$ as a function of the column offsets $(b,v)$. For each base column
$V$, the coefficient of $e^{-\alpha b+ikv}b^p$ in this expansion is
the row function
\begin{equation}\label{eq:rank-coefficient}
 e^{-\alpha a+iku}\sum_{j\ge p}\binom jp a^{j-p}
             C_{\alpha k j}(U,V).
\end{equation}
The finitely many functions $e^{-\alpha b+ikv}b^p$ are linearly
independent on the offset domain. This follows by Fourier projection
in $v$ and the same choice of sampling step and sequence uniqueness
used above. Their evaluation vectors at a finite list of actual
$(b,v)$ therefore span the full coefficient space. Solving this
finite evaluation system expresses every row function
\eqref{eq:rank-coefficient} as a linear combination of actual columns
of $K$.

For each pair $(\alpha,k)$ visible in the chosen base collections,
let $J_{\alpha k}$ be its largest nonzero degree and choose $U,V$
witnessing that degree. Using this $V$ in
\eqref{eq:rank-coefficient} for $0\le p\le J_{\alpha k}$ gives
$J_{\alpha k}+1$ linearly independent row functions for the pair.
Their polynomials have distinct degrees at the witnessing $U$.
These families are independent across pairs by the independence of
the corresponding exponential-polynomial functions in $(a,u)$ at
each base row. Consequently
\[
 \sum_{(\alpha,k)\ \mathrm{visible}}(J_{\alpha k}+1)\le s
\]
for every finite base collection. If there were arbitrarily many
labels through $L$ globally, choose any finite list exceeding the
bound in \eqref{eq:common-rank} and collect one witnessing base pair
for each label. Each label then contributes to the displayed sum,
which contradicts that bound. Thus the global truncation $K_L$
contains only finitely many labels. Any finite matrix witnessing a
larger rank for $K_L$ would involve only finitely many base endpoints,
where \eqref{eq:common-rank} already applies. For $L<0$ the truncation
is zero. This proves the expansion and rank assertions of
Theorem~\ref{thm:main}.

\section{The least order in a sector}
\label{sec:sector-orders}

Fix \(r\ge 2\). We first bound every amplitude with \(r\) shared
blocks from above, then give a polygon configuration with a matching
quadratic order bound in the other direction. Positivity and the
expansion from Theorem~\ref{thm:main} will give the zero angular mode
at the least order in the entire sector.

\subsection{An upper bound for all ordered tests}

Fix compatible \(U,V\) with \(m,\ell\) sites, respectively. Choose
\(\rho_x,\rho_y>0\) small enough that the enlarged boxes for the inner
marks, of radii proportional to \(\rho_x e^{-t}\), are mutually
disjoint and lie in \(\{|z|<2e^{-t}\}\). Choose the enlarged boxes for
the outer marks, of radii proportional to \(\rho_y\), to be mutually
disjoint and to lie in \(\{|z|>1\}\). These choices can be made
uniformly in \(\theta\) by using Euclidean separation of the marks
and taking the radii small enough to accommodate the enlargement.
For all sufficiently large \(t\) there are at least \(c_0t-C_0\)
disjoint, separated collars of fixed ratio in
\(\{2e^{-t}<|z|<1\}\), with universal \(c_0>0\) and \(C_0<\infty\).
Indeed, place successive collars at geometrically increasing radii,
leaving a fixed ratio of separation between neighbors.

Each shared block has a path in its cluster from an inner to an outer
mark. Restricting these paths to a collar yields \(r\) physical
crossings in distinct components of the collar, since a connection
in the collar would join the corresponding full clusters. By
Lemma~\ref{lem:packet} the conditional probability of this many
crossing components in any one collar is bounded by
\(C_1 e^{-c_1r^2}\) given the edges outside its support. Buffered
dual RSW also gives a uniformly positive conditional probability
of a circuit blocking all these crossings. Using the latter bound
for bounded \(r\), we obtain \(e^{-c_2r^2}\) for the conditional
probability of \(r\) or more crossings, with \(c_2>0\) independent
of \(r\).

The pattern also forces an arm from each site out to a fixed
fraction of its box radius. Every site belongs to a block with
another mark outside its box, including sites in private blocks.
By the fixed-ratio comparison in the enlarged boxes and
Lemma~\ref{lem:arms}, the conditional upper bounds for these
events, divided by \(a_\delta\), have limsup bounded by a constant
times \((\rho_x e^{-t})^{-d}\) and \(\rho_y^{-d}\) at inner and
outer sites, respectively. The comparison is uniform in the
exterior configurations. All the enlarged boxes and collar
supports are disjoint, so successive conditioning multiplies
these bounds. Fixing \(t,\theta\) before sending \(\delta\) to zero
and applying the normalization in \(F_{U,V}\) gives
\begin{equation}
  0\le F_{U,V}(t,\theta)
       \le C_{U,V}\,e^{-c r^2t} .
  \label{eq:sector-upper}
\end{equation}
Here \(c>0\) depends only on the model, and \(C_{U,V}\) can absorb
the bounded loss in the number of collars. The bound holds for
all sufficiently large \(t\) and all \(\theta\).

\subsection{A lower bound for paired polygons}

Take \(U_*,V_*\) to be the regular \(r\)-gons of radii \(1/4\)
and \(4\), with one mark in each shared block on each side and
the blocks ordered by the same rays. Set \(\theta=0\) and denote
the two mark radii by
\[
  b_-=e^{-t}/4,\qquad b_+=4.
\]
In the sector about each ray with opening angle \(2\pi/r\), we
construct a primal connection between the two marks and a dual
circuit separating the connection from the other sectors.

Use coordinates \((u,v)\) parallel and normal to the ray and put
\(\eta=1/(100r)\). The primal events are supported in the tube
\[
  b_-(1-\eta)<u<b_+(1+\eta),\qquad |v|<\eta u .
\]
For the dual circuit use the polygon with longitudinal sides
\(v=\pm 4\eta u\) and transverse caps at
\(a_-=b_-(1-4\eta)\) and \(a_+=b_+(1+4\eta)\).
The dual events are supported within strips of half-width
\(\eta u/3\) along these four sides, including neighborhoods of
the corners of the same width. The strips are disjoint from
the primal tube. The supports, including room for buffers, fit
strictly in their sector since their angular deviation from
the ray is less than \(\arctan(5\eta)<\pi/r\).

Here is a construction of the crossing events in these regions.
Subdivide the primal center line between the marks and the two
longitudinal sides of the dual polygon at equally spaced values
of \(\log u\), with spacing between \(\eta/20\) and \(\eta/10\).
This is possible by taking the number of intervals to be the
ceiling of \(10/\eta\) times the length in \(\log u\). The resulting
longitudinal spacings are between \(\eta u/20\) and \(\eta u/5\)
at the left endpoint \(u\). Subdivide the transverse caps at
intervals of length \(\eta a_\pm/10\). At each node require a
circuit of the corresponding color in a square annulus of inner
and outer sup-norm radii \(\eta u/200\) and \(\eta u/100\).
Between consecutive nodes require a path of that color within
a thin neighborhood of the joining segment, with one end in
each inner square. Such a path intersects both node circuits.

These link events can be enforced using axis-parallel buffered
RSW. For a link with smaller longitudinal coordinate \(u\), take
a square grid of spacing \(\varepsilon\), a sufficiently small
fixed multiple of \(\eta u\). Following the grid squares met by
the segment and inserting an adjacent square at each diagonal
step gives a nearest-neighbor path of their centers within
\(3\varepsilon\) of the segment. Its endpoints are in the two inner
squares, and it has a bounded number of steps because the segment
length is \(O(\eta u)\). At each grid center use a square annulus
with radii \(\varepsilon/10\) and \(\varepsilon/5\). Between adjacent
centers require a long crossing of the axis-parallel rectangle
with short sides centered at those centers and of length
\(\varepsilon/10\). Each crossing meets the circuits at both
centers. The union contains the required link, and its buffers
fit in the prescribed tube or strip when the fixed multiple
defining \(\varepsilon\) is small enough. The node annuli themselves
also fit with buffers in the prescribed regions. All the square
annuli and rectangles used here have fixed aspect ratios.

At either mark in the primal tube also require an arm to distance
\(\eta b_\pm/50\). The arm meets its end circuit because the mark
is inside the inner square and the arm reaches beyond the outer
square. The linked circuits then give the primal connection.
At a dual corner the two incident links meet the same circuit.
Concatenating the dual links with arcs of the node circuits
therefore gives a closed dual walk. Each link stays in a thin
neighborhood of its segment and each connecting arc stays in the
node box. Deforming the links and arcs to the polygon sides and
nodes within those neighborhoods gives winding number one about
the primal tube. Splitting the walk at repeated vertices yields
simple dual circuits whose winding numbers add to one. Some
circuit thus surrounds the tube, which is connected and disjoint
from the walk. All the containments have positive margins at fixed
\(t\), so the same construction works after lattice rounding for
sufficiently small \(\delta\).

The number of RSW requirements in one sector is bounded by
\(C_2 r(1+t)\), since the longitudinal lengths in \(\log u\) are
at most \(t+C_3\) and each link uses a bounded number of events.
Positive association bounds the probability of the joint primal
event below by the product of the marginal RSW and arm bounds.
Reveal its supporting edges. On the complementary edges the
conditional random-cluster law has positive association for
decreasing events, and buffered dual RSW gives a uniform
conditional lower bound for each dual requirement. The disjoint
primal and dual supports leave all the dual buffers available
after this conditioning. Multiplying the dual bounds by the
primal bound gives a factor of at least
\(e^{-C_4 r^2(1+t)}\) times the product of the \(2r\) arm
probabilities. The dual circuits ensure that the paired
connections belong to distinct clusters, so the joint event
implies the prescribed exact pattern.

By Lemma~\ref{lem:arms}, after division by \(a_\delta^{2r}\) the
product of the arm probabilities has liminf at least
\(c_r(b_-b_+)^{-rd}=c_r e^{rdt}\), with \(c_r>0\) independent of
\(t\). Taking the mesh limit at fixed \(t\) and multiplying by
\(e^{-rdt}\) now gives
\begin{equation}
  F_{U_*,V_*}(t,0)\ge c'_r e^{-C r^2t},
  \qquad t\ge 0 ,
  \label{eq:sector-lower}
\end{equation}
where \(C\) depends only on the model.

\subsection{The sector minimum and its zero angular mode}

The bound \eqref{eq:sector-lower} ensures that some coefficient
for \(U_*,V_*\) with \(\operatorname{Re}\alpha\le Cr^2\) is
nonzero. Otherwise truncation at a cutoff strictly above \(Cr^2\)
would give \(F_{U_*,V_*}(t,0)=o(e^{-Cr^2t})\). Finiteness of the
common label set below each cutoff now gives a smallest visible
real order \(A_r\) over all ordered tests in the sector, with
\(A_r\le Cr^2\).

Let \(J\) be the largest power of \(t\) visible at order \(A_r\)
over this sector, and fix a pair \(U,V\) realizing it. The uniform
expansion in angle gives
\begin{align}
  e^{A_rt}t^{-J}F_{U,V}(t,\theta)
    &= Q(t,\theta)+o(1), \label{eq:sector-leading}\\
  Q(t,\theta)
    &= \sum_{\operatorname{Re}\alpha=A_r,\ k}
       C_{\alpha kJ}(U,V)e^{-i(\operatorname{Im}\alpha)t+ik\theta}.
       \notag
\end{align}
All lower powers at the same order and terms of greater real
order vanish after this rescaling. The sum is finite and has a
nonzero coefficient.

For a finite sum of characters \(e^{-i\beta t+ik\theta}\), let
\(\langle\cdot\rangle_T\) denote the normalized average on
\([T,2T]\times[0,2\pi]\). A nonconstant character has average
tending to zero, by exact angular integration when \(k\ne 0\)
and by integration of the exponential when \(\beta\ne 0\).
Thus the limiting mean is the constant coefficient, and the
limiting mean square of the absolute value is the sum of the
squared moduli of the coefficients grouped by \((\beta,k)\).
For \(Q\) this mean square is strictly positive. If \(A_r<cr^2\),
then \eqref{eq:sector-upper} and \eqref{eq:sector-leading}
would give \(Q=o(1)\) uniformly in angle, contradicting its mean
square. This proves \(A_r\ge cr^2\).

The imaginary part of \(Q\) tends uniformly to zero by
\eqref{eq:sector-leading} and the reality of \(F_{U,V}\).
It is itself a finite character sum, so the same mean-square
identity shows that it vanishes identically. Nonnegativity of
the amplitude in \eqref{eq:sector-leading} gives \(Q_-=o(1)\)
uniformly in angle, where \(Q_-=\max\{-Q,0\}\). With
\(M=\sup_{t,\theta}|Q(t,\theta)|\), we have
\[
  |Q|^2\le M|Q|=M(Q+2Q_-).
\]
Averaging and letting \(T\to\infty\) shows that the constant
coefficient of \(Q\) is positive. It is precisely
\(C_{A_r,0,J}(U,V)\), so \(\alpha=A_r\) occurs with \(k=0\) in the
sector. This proves Theorem~\ref{thm:orders}.

\section*{AI assistance}
AI tools assisted with developing and checking the mathematical
arguments and with drafting and editing the manuscript. The checks
by AI agents were informal.

\end{document}